\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=0.93in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Strong edge colouring of bipartite graphs with one shore of degree at most four}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For finite simple bipartite graphs with maximum degree four on both
shores we prove a strong edge-colouring bound of 17. For shore degree
bounds \((4,D)\), \(D\ge5\), we prove the bound \(6D-8\). The proof
optimizes a column decomposition, colours three preferred columns
using independent outgoing-dominating sets, and colours the remaining
columns by a list-degree count. A separately verified finite computation
with reductions gives 16 colours whenever the smaller shore has at
most nine vertices, and for all 4-regular bipartite graphs with at most
eleven vertices per shore. In the connected regular range, exactly
five ordered-shore classes require 16; the nontrivial exceptions are
known cycle blow-ups. The unrestricted sixteen-colour conjecture
remains unresolved here. The all-order result is a paper proof, with
supporting sublemmas formally checked. The four specified cycle blow-up
examples are checked separately in Lean; the exhaustive finite
classification is computer-assisted, not a formal theorem certification.
\end{abstract}

\section{Setting, main results and prior work}
A strong edge colouring assigns colours to edges so that each colour
class is an induced matching. For a finite simple bipartite graph
\(G=(A,B;E)\) two distinct edges \(ab\) and \(cd\), where \(a,c\in A\)
and \(b,d\in B\), conflict precisely if \(a=c\), \(b=d\), \(ad\in E\)
or \(cb\in E\). Thus a strong edge colouring is a vertex colouring of
\(L(G)^2\), and its least number of colours is the strong chromatic
index \(\chi'_s(G)\).

The conjectured product bound for bipartite graphs, attributed to
Brualdi and Quinn Massey, and its equal-degree specialization due to
Faudree, Gy\'arf\'as, Schelp and Tuza, are discussed in Luo, Yu and
Zhou\cite[Conjectures 1--2]{luo}; their fractional and asymptotic
results do not establish the integral degree-four case. Huang, Yu and
Zhou\cite{huang} proved the \((3,D)\) case using a singular decomposition,
including a priority on full rows; their Section 4 describes an obstacle
to extending that framework. We build on this approach, with further
lexicographic objectives for selected column groups and a directed
independent-set argument that allows cycles. The independent-set kernel
method and the degree-list criterion\cite{choosability} used below
are classical. Correia's finite-degree estimate\cite{correia}
\(2ab-2a-2b+4\) specializes to \(6D-4\) for \((4,D)\), giving 20 and 26
at \(D=4,5\). Our bounds improve these particular values; the asymptotic
results of Luo et al. already beat \(6D-8\) for sufficiently large \(D\).
No global record over all \(D\), nor established priority, is claimed.

\begin{theorem}[All orders]
If \(G\) is finite, simple and bipartite with both shore degrees at most
four, then \(\chi'_s(G)\le17\). More generally, if the degree bounds
on \(A,B\) are \(4,D\), respectively, where \(D\ge5\), then
\(\chi'_s(G)\le6D-8\).
\end{theorem}

\begin{theorem}[Bounded orders, computer-assisted]
For a finite simple bipartite graph of maximum degree at most four,
\(\chi'_s(G)\le16\) if either shore has at most nine vertices, with no
size restriction on the other shore. In 4-regular graphs, 16 also
suffices through eleven vertices per shore. Connected 4-regular graphs
in that range admit at most 15 colours except \(K_{4,4}\) and the four
ordered-shore blow-ups of \(C_8\) described in Section~4, all having
strong chromatic index exactly 16. The latter four form three classes
if shore exchange is allowed.
\end{theorem}

It follows that a counterexample to the uniform 16 bound must have at
least ten vertices on each shore; if one exists, then a connected
4-regular counterexample exists with at least twelve vertices on each
shore. This last statement is existential and does not raise the
cutoff for all irregular counterexamples.

\section{Column decomposition and the all-order proof}
\subsection{Regular completion and directed conflicts}
Pad by isolates until \(|A|=Dt\), \(|B|=4t\) for an integer \(t\).
Pair deficient half-edges arbitrarily across the shores; their totals
are equal. Take \(D+1\) copies of the padded graph indexed modulo
\(D+1\). Keep old edges at shift zero. For each deficient pair \(ab\),
choose a nonzero shift, distinct among pairs with those endpoints, and
add an edge from every copy of \(a\) to the shifted copy of \(b\).
There are at most four pairs with the same endpoints. This produces a
simple \((4,D)\)-biregular graph containing the old graph; restriction
of a strong colouring suffices. We therefore suppose all degrees on
\(A\) are four and all on \(B\) are \(D\).

Give the \(D\) edges at every \(b\in B\) different column numbers.
Let \(r_i(a)\) be the number of edges of row \(a\in A\) in column \(i\).
A row supported in one column is full. Among finitely many assignments
lexicographically maximize, in order:
\begin{enumerate}
\item the number of full rows;
\item \(\sum_a\sum_{i=1}^{3}r_i(a)^2\);
\item \(\sum_a\sum_{i=4}^{\min(5,D)}r_i(a)^2\).
\end{enumerate}
For a fixed column \(j\), retain its edges (slots) and their nonempty
rows. A slot \(ab\) sends arcs to all slots in another retained row
\(x\) whenever \(xb\in E\); within a row put both arcs between each
pair of different slots. Distinct slots have distinct second endpoints.
Between rows a conflict is exactly a directed arc in at least one
direction, including when the witnessing cross edge lies outside the
column. A row \(x\) with \(r=r_j(x)\) receives precisely \(4-r\)
outside slots, one at each of its other neighbours in \(B\). Every
slot therefore has indegree \((r-1)+(4-r)=3\). Full rows have no
incoming outside slots, and do not conflict with each other.

\begin{lemma}[Full predecessor]
Every retained nonfull row receives a slot from a full row in its
column.
\end{lemma}
\begin{proof}
Otherwise simultaneously exchange each non-\(j\) edge \(xb\) of the
row with the \(j\)-slot at \(b\). Exchanges are at distinct vertices
of \(B\). Every donor was nonfull before the exchange, even if it
donates several slots; no full row is lost and \(x\) becomes full.
This contradicts the first objective.
\end{proof}

\begin{lemma}[Exchange inequalities]
Consider a slot \(ab\) sending to row \(x\) via edge \(xb\) in
column \(k\). Write \(r=r_j(a),s=r_j(x),p=r_k(a),t=r_k(x)\).
If \(j\le3\) and \(1\le r\le s\), then \(k\le3\),
\(t-p\ge s-r+2\) and \(r=s\le2\).
If \(j\in\{4,5\}\) and \(r=s=1\), then \(k\le5\) and
\(t-p\ge2\).
\end{lemma}
\begin{proof}
Since \(k\ne j\), \(s\le3\); if \(r\le s\), both rows are
nonfull. Exchanging the columns at \(b\) loses no full row, and a
gain is impossible by optimality. The half-change in the squares for
column \(j\) is \(s-r+1\), and that for \(k\) is \(p-t+1\).
For \(j\le3\) the positive contribution must be offset within that group,
so \(k\le3\), \(t-p\ge s-r+2\). Since \(t\le4-s\), we obtain
\(2s\le r+2\); together with \(1\le r\le s\) this forces \(r=s\le2\).
For \(j\in\{4,5\}\), \(r=s=1\), a \(k>5\) increases the third
objective and leaves the first two unchanged. If \(k\le3\), its half-change
must be strictly negative, because equality improves the third
objective. If \(k\) is in the same group, it must offset the positive
\(j\)-change. Both cases imply \(t-p\ge2\).
\end{proof}

\subsection{Four colours for each preferred column}
Fix \(j\le3\). Along every inter-row arc the count in \(j\) is
nonincreasing by the lemma. Label a retained row by an other column
among \(1,2,3\) having multiplicity at least two, if such a column
exists. The label is unique since the row contains a \(j\)-slot.
On an equal-count arc the recipient is labelled and the sender has
count at most one in that label. Give a labelled row of count \(r\)
level \(2r\), and an unlabelled row level \(2r+1\). Arcs cannot rise
in level; preserved-level inter-row arcs connect differently labelled
rows. Thus, on one representative per row, each equal-level graph is
bipartite with the two possible labels, or has only isolated vertices.

Every induced set of slots has an independent outgoing-dominating set.
Choose one surviving representative per nonempty row; process levels
from high to low, omitting representatives already receiving an arc
from a chosen one. At a level in the remaining bipartite digraph with
sides \(X,Y\), start at \(U=X\), put \(V=Y\setminus N^+(U)\), then
replace \(U\) by \(X\setminus N^+(V)\). Here \(N^+\) denotes outgoing
neighbours. The composite is inclusion-preserving and the iteration
from \(X\) descends, so reaches a fixed point. The resulting
\(U\cup V\) is independent, and sends an arc to every omitted vertex.
No upward arcs exist, and downward arcs between chosen levels have
already been handled by omissions; therefore the union of the choices
is independent. Each chosen slot covers its own row by two-way arcs.
If an omitted representative receives an arc from a chosen slot in a
different row, the same slot sends to all members of that destination
row. Thus this set dominates all unchosen slots outwards.

Give the set one colour, remove it, and repeat. A slot surviving
four rounds would have lost four distinct incoming neighbours, contrary
to the original bound three. Consequently every preferred column
admits at most four colours.

\subsection{The other columns}
Precolour all full \(j\)-rows from a common palette of \(P\) colours,
using distinct colours within each row. For a nonfull row \(x\), let
\(r=r_j(x)\), let \(h\) be the number of incoming full slots and put
\(q=4-r-h\). The full predecessor property gives \(h\ge1\), \(q\le2\).
All slots in that row share a list of at least \(P-h\) colours.
Suppose a smallest uncolourable induced graph \(H\) under these lists
exists. It is connected; each vertex has degree at least its list size
by deletion and extension. With \(u_x\) retained slots in occupied row
\(x\), counting internal edges and incoming inter-row edges gives
\[
 \sum_x u_x(P-h_x)\le\sum_{v\in H}\deg_H(v)
 \le\sum_x u_x(u_x-1+2q_x).
\]
An opposite arc or absent sender can only loosen the upper bound. Hence
\[
 0\le\sum_x u_x(u_x-r_x+q_x+3-P).
\]
For \(P=6\) every term is strictly negative, impossible. For \(P=5\)
every term is nonpositive; equality forces \(q=2\), \(u=r=h=1\) in
all occupied rows. All lists have size four and every indegree bound
contributes without double counting. Thus \(H\) is connected,
simple and 4-regular, with all incoming nonfull slots present.
For \(j=4\) or 5 every row receives from a singleton. The exchange lemma
forces a unique other column among the first five of multiplicity at
least two in the recipient and at most one in the sender. Adjacent
rows have distinct such labels. At most four labels exist.

The classical degree-choosability theorem\cite{choosability} says that
an uncolourable connected graph with lists of size at least the vertex
degree must have every block complete or an odd cycle. If this graph is
4-regular, a leaf block has a non-cut vertex of degree four, so is
\(K_5\). A cut vertex of this block would have no degree left for any
other block. The single-block case likewise forces \(K_5\). But the
labels properly colour \(H\) with at most four labels, ruling this out.
This proves the five-colour bound for columns 4 and 5 (only column 4
when \(D=4\)). Later columns use six colours. Disjoint palettes give
\(12+5=17\) for \(D=4\), and \(12+10+6(D-5)=6D-8\) for \(D\ge5\).
This proves Theorem 1. No efficient optimization algorithm for the
lexicographic decomposition is asserted.

\section{Reduction of the bounded smaller-shore case}
Suppose a counterexample with one shore of size at most nine exists.
Minimize its total vertices, then maximize its number of edges. Let
\(n\le m\) be its shore sizes, \(n\le9\). Adding an edge cannot reduce
the strong chromatic index; every pair of deficient vertices on
opposite shores is therefore adjacent. Deficient means degree less
than four. There are no isolated vertices or leaves, since a leaf edge
has at most \(3+9=12\) conflicts. Deleting a whole vertex preserves all
conflicts between surviving edges, since each witnessing cross edge
also survives; this need not hold for arbitrary edge deletion.

At a vertex \(b\) of degree two, each edge has at most
\(1+3+3+9=16\) conflicts. If either has fewer, remove \(b\), colour,
then return first the other edge and finally the cheaper edge. Both
steps see at most fifteen coloured conflicts. Thus both bounds attain
sixteen. Both neighbours of \(b\) have degree four and their other
three neighbours apiece are full, all six distinct, since a common
neighbour would overcount a conflict. There cannot be two degree-two
vertices on one shore. They cannot share a neighbour by these
equalities; if their neighbourhoods are disjoint, identifying them
would yield a smaller simple graph of the allowed degrees preserving
all old conflicts. If a degree-two vertex exists, its opposite shore
is entirely full by edge maximality.

If \(m\ge12\), that shore contributes at least \(3m\) edges, or
\(3m-1+6\) if it contains one degree-two vertex. The total is at most
36. The only remaining case is \(n=9,m=12\) with all larger-shore
degrees three. Huang, Yu and Zhou's \((3,4)\) theorem\cite{huang}
covers this case (in fact with 12 colours). Hence \(m\le11\).

If \(n\le7\), pad both shores to eleven with isolates. Fill margins to
four by integral flow from rows to columns, assigning unit capacity to
missing positions and deficit capacities to the source and sink
edges. For a cut with source-side row set \(S\) and sink-side column
set \(T\), write \(s=|S|,t=|T|\). Cancellation of the total deficit
shows the required cut condition is
\[
 e(S^c,T^c)\le44-4s-4t+st.
\]
For \(\max(s,t)\ge4\), the right side exceeds or equals
\(4(11-\max(s,t))\), an upper bound for the left side. Otherwise the
right side is at least 29 whereas the whole graph has at most 28 edges.
Integral flow gives a regular completion at order eleven.

It remains that \(n=8\) or 9. With deficiencies on both shores, all
are unit deficits and the deficient vertices induce a complete
rectangle; at most three vertices on each side are deficient. The two
counts are equal modulo four by equality of total degrees, hence
both equal some \(t\in\{1,2,3\}\) and \(m=n\). Pair them as
\(a_i,b_i\). There are \(4(n-t)-t(3-t)\ge20\) full-to-full edges.
For each \(i\), choose such an edge \(x_i y_i\) with \(x_i b_i\) and
\(a_i y_i\) absent, all \(x_i\) distinct and all \(y_i\) distinct.
At step \(i\) at most \((3-t)+(i-1)\le2\) members on either shore
are excluded by adjacency or previous choices, ruling out at most
sixteen edges. Select all edges before changing any. Replace each
\(x_i y_i\) by \(x_i b_i,a_i y_i\). The result is regular.

If one shore is full, the smaller is full by degree counting. Let
\(d=m-n\). Total larger-shore deficit is \(4d\). If \(d=0\), it is
regular. If every individual deficit is at most \(d>0\), assign each
column a consecutive run of that length in a cyclically repeating
sequence of \(d\) new rows; no row repeats within a run, and each new
row gets four edges. The only failure is \(d=1\) with deficits
\(2,1,1\). Delete the degree-two column \(b\), and match its two
formerly adjacent rows to the two degree-three columns; these added
edges were absent by the full-neighbour property. This gives a regular
square of size \(n\).

Thus we need colourings of the regular bases and two finite families
of reversed modifications, rather than merely colourings transferred
through arbitrary edge removal. Reverse the degree-two construction by
removing two independent edges of a regular square and adjoining a
column joined to their former row endpoints. Reverse the balanced
rectangle by choosing deficient centres, their bijection and distinct
peripheral endpoints in a regular square, with the two edges
\(x_i b_i,a_i y_i\) present and \(x_i y_i\) absent, and undoing the
changes. All regular bases of order eight and nine, including
\emph{disconnected} ones, must enter the reverse searches.

\section{Computer-assisted coverage and strong colour witnesses}
\subsection{Regular census and completeness}
Each connected ordered-shore isomorphism representative of a
4-regular graph with \(4\le n\le11\) was covered in the archived
computation. There is no positive regular order below four.
Disconnected components are balanced and can reuse colours.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Vertices per shore & All classes & Connected & Connected requiring 16\\
\midrule
4&1&1&1\\
5&1&1&0\\
6&4&4&0\\
7&16&16&0\\
8&194&193&4\\
9&3,529&3,528&0\\
10&121,790&121,785&0\\
11&5,582,612&5,582,592&0\\
\bottomrule
\end{tabular}
\end{center}
There are 5,708,120 connected representatives. Candidate generation
uses genbg in nauty 2.8.9\cite{nauty}. Membership, distinctness and
coverage are checked separately, not assumed from the generator.
Graph6 input is decoded into incidence matrices and checked for
bipartition, connectivity and the degree margins. Canonicalization
starts with the single ordered row cell. Split cells by histograms of
common-neighbour counts against existing cells, choosing the first
successful refinement and ordering pieces lexicographically. When
stable, individualize a row of the first smallest cell containing
nonidentical rows and restart refinement. Branch over every member;
identical rows yield identical subtrees so branch once and multiply
counts of attaining orders by their multiplicity. At a leaf all cells
contain identical rows, and their within-cell order contributes the
product of factorials. Sort column bit vectors and pack all \(n^2\)
bits, retaining the minimum over leaves. These keys are invariant under
independent relabelling of the shores, and equal keys exhibit an
isomorphism. All keys, across all shards at fixed \(n\), are checked
for duplicates.

The count of row orders attaining the minimum times the product of
column twin factorials equals the shore-preserving automorphism order
\(g\): each attaining order is matched to precisely that many column
bijections, yielding all isomorphisms to the canonical representative.
The labelled mass represented is \((n!)^2/g\). Exact 128-bit sums of
these orbit masses are checked independently. Let \(T_n\) count labelled
matrices with margins four and \(C_n\) the connected count. In counting
\(T_n\), fill a row by choosing \(t_i\) from \(b_i\) columns needing
\(i=1,\ldots,4\) entries, where \(\sum_i t_i=4\), with multiplicity
\(\prod_i\binom{b_i}{t_i}\). Move chosen columns to the next lower bin.
This counts every matrix once. Removing the balanced component of the
first row gives, with \(T_0=1\),
\[
 C_n=T_n-\sum_{1\le k<n}\binom{n-1}{k-1}\binom nk C_kT_{n-k}.
\]
At every order these labelled counts match the orbit sums, including
\[ C_{11}=7{,}722{,}015{,}007{,}766{,}126{,}760{,}000. \]
Together with distinctness and membership, equality of total masses
establishes coverage. Numerical sequences for all ordered-shore classes
and labelled matrices are known\cite{oeis}; the independent audit
compared them and subtracted disconnected component contributions.
Neither their counts nor the previously known regular cases through
order seven\cite{lu} are new classification claims.

The independent audit also counts all classes directly by Burnside's
lemma. For row and column permutation types \(\lambda,\mu\), a rectangle
formed from cycles of lengths \(a,b\) has \(g=\gcd(a,b)\) cell orbits.
Selecting \(t\) orbits contributes \(tb/g\) ones per row and \(ta/g\)
per column, with multiplicity \(\binom gt\). A recursion over row cycles
fills residual column-cycle demands, requiring four entries per row
and zero residual demand at termination. Weight each pair of types by
its permutation class sizes and divide by \((n!)^2\) to obtain the
ordered-shore orbit total. Subtract unordered multisets of smaller
balanced connected components for the connected counts; the identity
permutation pair gives the labelled total. The reviewer independently
verified membership and used dense nauty's ordered two-cell canonical
partition, storing full matrix keys and sorting exact keys across
shards. This check shares the nauty distribution with the generator;
the original library-independent canonicalization and the independent
Burnside count mitigate that dependency. Negative controls rejected a
row-permuted duplicate, missing edge, and within-shore edge.

The original colour engine strips conflict vertices of degree below
its chosen palette size, searches with saturation-degree branching
and finite restart budgets, and reverses the removals greedily. It
verifies same-colour pairs directly by endpoint and cross-edge
incidence. A separate engine extracts induced matchings from the
incidence matrix, checking distinct row and column endpoints, exactly
one occupied entry per selected row in the selected submatrix,
disjointness and full coverage. Both find and check positive witnesses
for all claimed instances; no lower bound is inferred from failed
search. The independent audit implemented separate canonical-order
and orbit checks, reverse-move enumeration and a separate witness
engine (greedy extraction and displacement fallback).

\subsection{Exact small indices and exceptional classes}
At \(n=4\) all sixteen edges conflict. At \(n=5\) the complement is a
matching and at \(n=6\) it is 2-regular. An induced matching of size
\(s\) requires \(s-1\) missing entries at each selected row and column.
Thus for \(n=5\) only pairs are possible. At \(n=6\), triples require
an entire complementary 6-cycle component. There are zero or two such
components; lower bounds 12 or 11 follow, respectively. The archived
small exact checks and explicit witnesses attain indices
\(16,10,12,11,12,12\) in the original six-row order (one graph at
\(n=4\), one at \(n=5\), four at \(n=6\)). The two methods respectively
partition by maximal compatible sets and perform exhaustive colour
branching; their recorded node guards were not exhausted.

At \(n=8\), four connected representatives admit no induced triple,
verified separately by compatibility neighbourhoods and raw endpoint
triples. With 32 edges, they require at least 16 colours. Their twin
quotient is \(C_8\): four vertices on each side of degree two, with
cyclic class sizes
\[
 (a,b,4-a,4-b,a,b,4-a,4-b),\qquad a,b\in\{1,2\}.
\]
Pair opposite edge bundles bijectively for a direct 16-colouring.
Shore-preserving reflections can complement either parameter, and a
shore exchange interchanges them. Thus four ordered-shore classes are
three unoriented-shore classes. This equality family is already known
from the matching-extremal theorem of Faudree et al.\cite{faudree};
our finite conclusion excludes any other connected 16-requiring graph
through the stated cutoff. All other connected cases admit 15 colours
by positive certificates, not necessarily exactly 15.

\subsection{Reverse constructions}
All regular bases at \(n=8,9\), including disconnected ones, enter both
reverse searches from Section~3. For the added-column construction
there are \(\binom{4n}{2}-2n\binom42\) independent unordered edge
pairs per base. For the rectangle construction, two independent
implementations select the central rectangle before outside endpoints,
or incrementally build central pairs and peripheral edges. An
independent audit represents a single reverse move by \((a,b,x,y)\)
with \(ab,xb,ay\) present and \(xy\) absent. Two moves are compatible
if their row supports and column supports are disjoint and both
crossed central entries are present. A \(t\)-clique of moves is
therefore exactly the required central rectangle with paired centres
and distinct outside endpoints. Index-decreasing enumeration of
cliques removes permutations of the moves, not duplicate outputs.
Every forward completion in Section~3 is reversible, up to relabelling.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
\(n\)&Bases&Added column&\(t=1\)&\(t=2\)&\(t=3\)\\\midrule
8&194&77,600&34,672&42,972&6\\
9&3,529&1,842,138&783,704&971,728&186\\\bottomrule
\end{tabular}
\end{center}
The 3,753,006 outputs count constructions with repetitions, not distinct
graphs. Checked 16-colour witnesses for every construction, the regular
census and the reductions prove Theorem 2. The frozen review confirms
membership, completeness, distinctness and independent colouring checks
under ordinary computational trust; none is a heuristic extrapolation.

\section{Evidence reproducibility and formal limits}
The original archived scripts generate graph6 representatives, verify
canonical keys and orbit masses, run two colour engines and check both
reverse constructions. The separately archived model-based independent
audit reproduced the census, masses, witness and local checks and the
original replay. The first reviewer-added concatenation of shard mass
reports used shard-index order, whereas the source archived reports were
ordered by order then count. Every (count,mass) pair was the same;
at order eleven the archived order corresponds to shard indices
0,3,1,2. Sorting the new comparison numerically by order and count
corrected the mismatch and a fresh replay confirmed the result. No
original verifier, source data or theorem was changed. This fixes a
comparison-order issue, not a gap in coverage or a new mathematical
repair.

The independent local stress tests covered all 262,144 directed
3-by-3 bipartite relations with arcs allowed in both directions;
576 required all three strict updates. The tests include two-row
swaps for \(D=4,\ldots,8\), degree-sum tight cases, and all 1,024
orientations of \(K_5\) (24 labelled regular tournaments, no proper
four-label assignment). They supplement, not replace, the paper proof.

Lean 4.19.0 with Std checked the abstract preferred-column theorem
under the stated row-count, directed-arc and exchange hypotheses,
together with seven local arithmetic implications. A subsequent Lean
4.37.0-rc1 companion checks 26 named statements. It replays five of the
abstract kernel and colouring results, verifies the fixed-column
conflict and incoming-count identities for an actual bipartite adjacency
relation, full-row nonconflict, and the four-colour bound for a fixed
column under the supplied exchange and multiplicity hypotheses. It also
checks the four specified parameter choices of the known $C_8$ blow-up
family: the exact 32-edge count in the complete-bundle model, obstruction
to 15 colours, and explicit 16-colourings. The recorded solution axiom
lists use only the standard Lean principles. This does not formalize
regularization, the global optimizing decomposition and exchange
derivation, the five- or six-colour steps, the general 17 or $6D-8$
theorem, or the complete enumeration and classification. The archived
finite proof uses conventional compiler/runtime trust; assertions were
enabled. These are partial formal checks.

\section{Scope and disclosure}
At palette size four the final degree sum no longer forces equality;
the preceding proof does not prove the general bound of 16. The finite
results do not settle that conjecture. The extremal blow-up family of
Faudree et al.~\cite{faudree} and the matrix-count sequence are already
known. The search for prior work was limited and does not establish
priority for the refinements proved here.

AI tools were used for mathematical exploration, proof development,
exact computations, independent reconstruction of the written arguments
and computational checks in separate AI-assisted review, formalization,
and editorial preparation. The finite claims use exact combinatorial
enumeration and explicit colour witnesses, rather than numerical
estimates or agreement between language models alone. The scope of
the Lean verification is stated above.


\begin{thebibliography}{9}
\bibitem{luo} Luo, Yu and Zhou, arXiv:2611.10883v1 (2026), pp.~1--2.
\url{https://arxiv.org/abs/2611.10883v1}.
\bibitem{huang} Huang, Yu and Zhou, Theorem 1.5 and Sections 2,4,
arXiv:1806.07017; Discrete Mathematics (2017),
\url{https://doi.org/10.1016/j.disc.2016.10.016}.
\bibitem{faudree} R. J. Faudree, A. Gy\'arf\'as, R. H. Schelp and Z. Tuza,
\emph{Induced matchings in bipartite graphs}, Discrete Mathematics
78 (1989), 83--87, Theorems 1--2.
\bibitem{choosability} O. V. Borodin and independently P. Erd\H{o}s,
A. L. Rubin and H. Taylor, degree-choosability theorem;
Erd\H{o}s, Rubin and Taylor, \emph{Choosability in graphs},
Congressus Numerantium 26 (1979), 125--157.
\bibitem{lu} Lu and Feng, arXiv:2612.09046v1, Theorem 1.1.
\url{https://arxiv.org/abs/2612.09046v1}.
\bibitem{correia} Correia, \emph{Explicit Finite-Degree Bounds for the
Strong Chromatic Index of General and Bipartite Graphs},
\url{https://doi.org/10.5281/zenodo.25408223}, Section 3 of public
source. \url{https://github.com/Toolbloxindex/solved-problems/tree/main/research/strong-edge-coloring-finite-degree}.
\bibitem{nauty} B. D. McKay and A. Piperno, \emph{Practical graph
isomorphism, II}, Journal of Symbolic Computation 60 (2014), 94--112.
\bibitem{oeis} OEIS A000513 and A058528, matrix enumeration data cited
only for numerical comparison. \url{https://oeis.org/A000513};
\url{https://oeis.org/A058528}.
\end{thebibliography}
\end{document}